\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs,tikz,fancyhdr}
\usepackage[margin=1.12in,top=1.05in,bottom=1.07in,headheight=15pt]{geometry}
\definecolor{ink}{HTML}{18364C}
\definecolor{sea}{HTML}{006E70}
\definecolor{rust}{HTML}{AD4726}
\usepackage[colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdftitle={Perturbative Closure and Functional Transcendence in a Deformed Sunrise Integral},pdfauthor={Adam Guetz}}
\newtheorem{thm}{Theorem}

\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}
\newtheorem{cor}[lem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathcal P}
\newcommand{\LL}{\mathcal L}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\SL}{SL}

\DeclareMathOperator{\atanh}{arctanh}
\title{\color{ink}\bfseries Perturbative Closure and Functional\\ Transcendence in a Deformed Sunrise Integral}
\author{Adam Guetz\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}. See ``A note on process'' for authorship and review status.}}
\date{December 15, 2026}
\begin{document}
\maketitle
\begin{abstract}
An alternating deformation of the equal-mass sunrise integral, with
deformation parameter $t$ and momentum variable $s$, has a convergent
Taylor expansion in $t$ whose coefficients all lie in the $\Q(s)$-span
of $1$, the undeformed integral and its momentum derivative. Yet for any
$m$ real deformations $0<|t_i|<1$ with distinct squares, the deformed
integrals and their momentum derivatives are $2m$ algebraically
independent functions over the field generated by all the coefficients,
their derivatives and the absolute elliptic periods of the whole pencil.
An integration-by-parts recurrence gives the first assertion. For the
second, the growth of a real sublevel area prevents the affine monodromy
at infinity from splitting. At fixed momentum $s=1$ the coefficients
become signed, scaled remainders of a known series for $\pi^2$. In the
deformation variable, the integral and its discontinuity, with their
first derivatives, are four algebraically independent functions over a
field containing the homogeneous solutions and a logarithm. On the
positive cut, the upper boundary value minus the lower one, divided by
$9\pi i/2$, is a normalized hypergeometric solution minus one ninth of
the real elliptic period. Over $\C(t)$ the least order of an algebraic
differential equation for the integral is three, and the least order of
a homogeneous linear one is four.
\end{abstract}

\section{Two ways of varying a period}

The coefficient of every power of a parameter can belong to a small
differential field even when the sum of the series lies outside it.
Here this occurs for a positive integral with two parameters. The first,
$s$, is the dimensionless momentum variable of the equal-mass sunrise
graph. The second, $t$, changes the coefficients of its denominator in
opposite directions on the two orientations of a triangle.

For $x=e^u$, $y=e^v$, put
\begin{align}
 H&=(1+x+y)(1+x^{-1}+y^{-1}),&
 C&=\frac{(x-y)(y-1)(1-x)}{xy},\nonumber\\
 H_t&=H+tC,&
 S_t(s)&=\int_{\R^2}\frac{\dd u\dd v}{H_t-s}.
 \label{eq:integral}
\end{align}
Initially $s<9$ and $|t|<1$ are real. Write $S=S_0$. Interchanging $x,y$
reverses $C$ and gives $S_{-t}=S_t$. Our normalization agrees at $t=0$
with the two-dimensional integral of Bloch and Vanhove \cite[\S5]{BV}.
For a fixed $t$, multiplication by $xy$ gives the affine cubic
\[
 f_{s,t}=(1+x+y)(x+y+xy)-sxy+t(x-y)(y-1)(1-x).
\]
On a smooth projective fiber take the absolute periods of the residue
of $\dd x\wedge\dd y/f_{s,t}$ along a locally constant homology basis.
Let $\PP$ be the field over $\C(s)$ generated by these periods and
their first $s$-derivatives for \emph{every} real $|t|<1$. All are regarded
as meromorphic germs at $s=2$, a common smooth point by
Lemma~\ref{lem:quartic}. No assertion about their values at $2$ is intended.

\begin{thm}[Coefficients and sums]\label{thm:main}
For $S_t(s)=\sum_{k\ge0}t^{2k}J_k(s)$, the series converges locally
normally for $\Re s<9$, $|t|<1$, and has radius exactly one in $t$
at each real $s<9$. For every $k,r\ge0$,
\begin{equation}\label{eq:span}
 \partial_s^r J_k\in\Q(s)+\Q(s)S+\Q(s)S'.
\end{equation}
In particular $\mathcal E=\PP(\partial_s^r J_k:k,r\ge0)=\PP(S,S')$.
For any real $0<|t_i|<1$ with pairwise distinct squares,
\begin{equation}\label{eq:jumpdegree}
 \trdeg_{\mathcal E}\mathcal E\big(S_{t_i},\partial_s S_{t_i}:1\le i\le m\big)=2m.
\end{equation}
\end{thm}

The choice of base field in \eqref{eq:jumpdegree} matters. It already
contains the absolute periods of the deformed fibers under consideration.
The extra functions come from integration over a domain with boundary.
The infinite sequence of coefficients determines the sum analytically.
The field generated by that sequence uses only finitely many elements
in each rational expression.

For the second direction, fix $s=1$ and vary $t$. Write $F(t)=S_t(1)$,
$\ell=\atanh t$ and
\begin{equation}\label{eq:L}
 \theta=\tfrac12 t\partial_t,\qquad
 L=\theta^2+3t^2(3\theta+1)(3\theta+2),\qquad W=\ker L.
\end{equation}
Work now at $t=1/2$ and take derivatives in $t$. Let $T$ continue germs
once counterclockwise around $1$ along a stem on the real interval
$(1/2,1)$. Put
\[
 B=\frac{TF-F}{-9\pi i/2},\qquad K=\C(t)(W,W',\ell).
\]
Here $W,W'$ denote a basis of solutions and its derivatives.

\begin{thm}[The transverse equation]\label{thm:transverse}
The two inhomogeneous equations are
\begin{equation}\label{eq:inhom}
 LF=\frac{21t^2}{2(1-t^2)}+\frac92t\ell,\qquad LB=t.
\end{equation}
The discontinuity extends along the specified stem to $B(1)=0$,
$B'(1)=1/3$. Moreover
\[
 \trdeg_K K(B,B',F,F')=4.
\]
Among nonzero linear operators over $\C(t)$ taking $F$ to a rational
function the minimum order is three. Among those annihilating $F$ it is four.
\end{thm}

The bridge between the two directions is a scalar recurrence for
$J_k(1)$. It exhibits two series of radius $1/\sqrt{27}$ whose
coefficientwise sum has radius one. Section~\ref{sec:square} identifies
the cancellations with a positive integral for the remainder of a
hypergeometric sum. Section~\ref{sec:cycles} recovers these remainders
as moments of the discontinuity and determines the real period in
the comparison with local mirror symmetry.

\subsection{Relation to earlier work}

The reduction of equal-mass sunrise integrals to two master integrals
is classical \cite{LR}. The recurrence below handles the entire sequence
of powers of one alternating numerator by a single vector field.
The ambient toric family already occurs in the sunset literature
\cite{BKV,KNS}. Section~\ref{sec:geometry} identifies the parameter map
and distinguishes this deformation from a variation of the three masses.

For the symmetric integral, Long \cite[Theorem 3 and \S5]{Long} gives the
functional independence of $S,S'$ over the homogeneous period field.
The proof of Theorem~\ref{thm:main} uses the same principle of affine
translations. Here one needs simultaneously independent translations
for all the chosen parameters. An area estimate replaces a search for
a rational particular solution in the momentum direction. No comparison
theorem for numerical periods is used.

The transverse homogeneous operator and the equation for $B$ have
precedents in local mirror symmetry \cite{KZ,KW}. The positive domain
selects a particular solution and a further extension involving $\ell$.
The composition of successive extensions is a general source of
commutators \cite{Esk}. For a general criterion for the full unipotent
radical of a product of differential operators see \cite[Theorem 2.1]{Ber}. We compute the commutator on the functions
themselves. In discussing minimal order we distinguish a differential
identity for the integrand from an equation for a particular integral,
as in \cite{LV}. The forcing allowed in the latter equation affects the answer.

\section{The coefficient recurrence}\label{sec:geometry}

The homogenization of $f_{s,t}$, with third coordinate $z$, is
\begin{equation}\label{eq:toric}
 (1+t)(xy^2+yz^2+zx^2)+(1-t)(x^2y+y^2z+z^2x)+(3-s)xyz.
\end{equation}
After division by $1+t$ this is the cubic of \cite[(3.12)]{KNS} with
$m_1=m_2=m_3=(1-t)/(1+t)$ and $u_{\rm tor}=(3-s)/(1+t)$.
The ratio of the products of the two triples of cyclic coefficients
is invariant under diagonal rescaling. It equals one for a denominator
built from $(\sum m_i^2 x_i)(\sum 1/x_i)-s$ and differs from one here
for $0<|t|<1$ real. Thus the physical mass specialization of
\cite[(3.16)]{KNS} does not account for this direction.

Set $q=(x/y,y,1/x)$, $w_i=\log q_i$ and
\[
 T_0=\sum_i(q_i+q_i^{-1})=H-3,\qquad
 G=\sum_i(q_i-q_i^{-1}),\qquad A=H-s.
\]
Then $G^2=C^2$ and $T_0\pm G\ge6$ by the arithmetic-geometric mean
inequality. In particular $|C|\le H-9$. The range
$r=\max(0,u,v)-\min(0,u,v)$ equals $\max_i|w_i|$. For real $|t|<1$,
\begin{equation}\label{eq:range}
 (1-|t|)e^r\le H_t\le (9+6|t|)e^r .
\end{equation}
The six exponential terms have positive coefficients and their exponent
vectors span the plane. Hence $H_t$ is strictly convex. At zero,
$C=O(r^3)$ and $H=9+u^2+v^2+(u-v)^2+O(r^4)$.
The minimum, quadratic part and range controlling growth are common
to the pencil.

For complex $\Re s<9$, $|t|<1$ the geometric expansion is dominated by
$1/((1-|t|)(H-\Re s))$, integrable uniformly on compact parameter sets.
Reflection removes the odd powers. The even coefficients are
\begin{equation}\label{eq:J}
 J_k(s)=\int_{\R^2}\frac{C^{2k}}{A^{2k+1}}\dd u\dd v .
\end{equation}
The same estimates justify all fixed $s$-derivatives.

\begin{prop}\label{prop:step}
For every $k\ge1$,
\begin{align}
 k(2k-1)J_k={}&(k-2)(2k-1)J_{k-1}
 +[30k-6-(2k+2)s]J_{k-1}'\nonumber\\
 &-\tfrac32(s-1)(s-9)J_{k-1}'' . \label{eq:step}
\end{align}
\end{prop}
\begin{proof}
In the plane $\sum w_i=0$ use its induced Euclidean metric. Its area
element is $\sqrt3\dd u\dd v$. Let $P$ be orthogonal projection onto
this plane, $g_i=q_i-q_i^{-1}$, $h_i=q_i+q_i^{-1}$ and $V=\nabla T_0=Pg$.
Then
\begin{equation}\label{eq:grad}
 \operatorname{div}V=\tfrac23 T_0,\quad
 |V|^2=\tfrac12 T_0^2+\tfrac16G^2-2T_0-6,\quad
 V\cdot\nabla G=(\tfrac23T_0+2)G .
\end{equation}
The first identity traces $P\operatorname{diag}(h)$. For the others,
expand $g\cdot Pg$ and $h\cdot Pg$ using
$\sum q_i^2=(\sum q_i)^2-2\sum q_i^{-1}$ and its reciprocal analogue.

Integrate $(3/k)\operatorname{div}(G^{2k-2}V/A^{2k})$ on expanding
hexagons $r\le R$. The flux is $O(Re^{-R})$ since $V,G=O(e^r)$
and $|A|\gg e^r$ at infinity. In the product rule, the term
$-6|V|^2$ supplies $-G^2$ by \eqref{eq:grad}. Moving it across gives
\[
 J_k=\int_{\R^2}\frac{G^{2k-2}}{A^{2k+1}}
 \left[\frac Ak\big((4k-2)T_0+12k-12\big)-3T_0^2+12T_0+36\right]\dd u\dd v .
\]
At $k=1$ the derivative of the constant power is zero throughout.
Substitute $T_0=A+s-3$. The factors $A^2,A,1$ in the bracket
integrate against the prefactor to $J_{k-1}$, $J_{k-1}'/(2k-1)$ and
$J_{k-1}''/(2k(2k-1))$, respectively. This yields \eqref{eq:step}.
\end{proof}

For $p=s(s-1)(s-9)$ the symmetric equation \cite[(5.1)--(5.2)]{BV} is
\begin{equation}\label{eq:symmetric}
 (pS')'+(s-3)S=-6 .
\end{equation}
It makes the space on the right of \eqref{eq:span} stable under
differentiation. Induction from $J_0=S$ proves \eqref{eq:span}.
For example,
\[
 J_1=\frac9s+\frac{s-9}{2s}\big(S+(s-3)S'\big).
\]
Apparent poles in reduced formulas need not be present in the integral.
Indeed, at $a=0,1$ expand $S(a+h)=\sum c_jh^j$ with $c_{-1}=0$.
Equation \eqref{eq:symmetric} gives
\[
 p'(a)(j+1)^2c_{j+1}
 +\big[(3a-10)j(j+1)+a-3\big]c_j+j^2c_{j-1}=-6\delta_{j0}.
\]
The pivot never vanishes. The polynomial recurrence \eqref{eq:step}
thus puts every $J_k^{(r)}(a)$ in $\Q+\Q S(a)$.

\begin{prop}\label{prop:limit}
For every real $s<9$ one has $\lim_{k\to\infty}k^2 J_k(s)=3/8$.
Moreover $J_k(1)\le 3/(8k^2)$ for $k\ge1$.
\end{prop}
\begin{proof}
In each of the six orderings of $0,u,v$, let $a,b$ be exponentials
of the negatives of the adjacent gaps. Passing from $(u,v)$ to the
gaps has absolute determinant one. After rescaling the smallest
coordinate to one the three positive coordinates are $1,1/b,1/(ab)$.
Multiplication of $A,|C|$ by $ab$ gives respectively
\[
 D_s=(1+a)(1+b)(1+ab)+(1-s)ab,\qquad N=(1-a)(1-b)(1-ab).
\]
Consequently $J_k=6\int_{[0,1]^2}(N/D_s)^{2k}\dd a\dd b/D_s$.
The bound $(1+a)(1+b)(1+ab)\ge8ab$ gives positivity of $D_s$
in the interior and on the edges away from the axes. On the axes it
is at least one. The ratio is strictly below one except at the origin,
where it is $1-2(a+b)+O((a+b)^2)$. Thus $N/D_s\le e^{-c_s(a+b)}$
for some $c_s>0$ by compactness. Scaling $a=X/k,b=Y/k$ and using
dominated convergence gives $6\int_{\R_+^2} e^{-4(X+Y)}\dd X\dd Y=3/8$.
At $s=1$ take $c_s=2$ by $(1-a)/(1+a)\le e^{-2a}$ and use $D_1\ge1$.
\end{proof}
The radius assertion follows by the root test. It remains to decide
what happens when a convergent series is summed.

\section{Independent periods as momentum varies}

The proof has two parts. A singular fiber unique to a nonzero deformation
isolates its two-dimensional period space in the joint monodromy group.
The growth of the positive domain then forces translations on each space.

\begin{lem}\label{lem:quartic}
Let $q(y)=\disc_x f_{s,t}$, and put
\[
 U=(1-t^2)s+12t^2,\quad V=U-1-3t^2,\quad
 P_2=(s^2+27t^2)(s-9)VU.
\]
The discriminant of $q$ is $256(s^2+27t^2)(s-9)V^3$.
The residue periods satisfy $\LL_t w=0$ for
\begin{equation}\label{eq:pf}
 \LL_t=P_2\partial_s^2+
 \left(P_2'-2(1-t^2)P_2/U\right)\partial_s
 +(s-3)\left(U^2-3t^2(t^2+3)^2\right).
\end{equation}
The coefficient of $\partial_s$ is read after cancellation.
\end{lem}
\begin{proof}
With $\alpha=1-t,\ \beta=1+t$ the three coefficients of $f_{s,t}$
in descending powers of $x$ are
\[
 \alpha y+\beta,\qquad \beta y^2+(3-s)y+\alpha,\qquad
 y(\alpha y+\beta).
\]
The discriminant calculation follows by expansion. The identity
$f_x^2=q$ on the curve identifies the residue with $\pm\dd y/\sqrt q$.
A squarefree quartic gives a connected double cover of genus one.
Its birational plane cubic is smooth since its arithmetic genus is one.
The differential is holomorphic, including at infinity.

Here are details of the polynomial check for \eqref{eq:pf}. Denote the
coefficients of $\partial_s$ and $1$ by $P_1,P_0$, and put
\[
 H_*=P_2(3q_s^2-2qq_{ss})-2P_1qq_s+4P_0q^2 .
\]
There is an $R$ of degree at most six in $y$ with
$4qR_y-6q_yR=H_*$. To reproduce the identity, form the nine rows
indexed by $i=0,\ldots,8$ with entries
\[
 A_{ij}=(4j-6(i-j+1))[y^{i-j+1}]q,\quad 0\le j\le6,
 \qquad b_i=[y^i]H_* ,
\]
taking missing coefficients to be zero. Elimination over $\Q(t,s)$
gives pivot columns $0,\ldots,6$ in $[A\mid b]$ and two zero rows.
The degree-nine terms cancel. Appendix~\ref{app:code} gives the complete
exact check. After division by $4q^{5/2}$ the identity becomes
$\LL_t(\dd y/\sqrt q)=\mathrm d_y(R/q^{3/2})$.
Locally one may lift fixed contours avoiding the branch points and
differentiate under the integral. The polynomial identity on periods
extends across exceptional denominators in the computation wherever
the fibers remain smooth, by analytic dependence on both parameters.
\end{proof}

\begin{lem}\label{lem:product}
For any finite set of real $|t_i|<1$ with distinct squares, the Zariski
closure of simultaneous monodromy on the absolute periods is
$\prod_i\SL_2(\C)$.
\end{lem}
\begin{proof}
Work on the sphere with all singular fibers, operator singularities
and infinity removed. For $q=ay^4+by^3+cy^2+dy+e$, its invariant
$I=12ae-3bd+c^2$ is
\[
 I=(s-3)\big[24t^2(s-9)+s^3-9s^2+3s-3\big].
\]
Thus $j=256I^3/\disc_y q$ has a pole at $9$ since $I(9)=144$.
Each cubic has a section at a coordinate vertex. Nonconstant $j$ gives
finite-index monodromy in $\SL_2(\mathbb Z)$
\cite[\S2.2(1)]{UU}, hence Zariski closure $\SL_2(\C)$.
Removing additional regular points does not decrease the image.
The map from complexified cycles to period germs is nonzero and its
kernel is invariant. Irreducibility makes it injective. In particular
the two periods span the solution space in \eqref{eq:pf}.

For $t\ne0$ take $p_t=3i\sqrt3\,|t|$. The real linear factors $U,V$
have no zero there. Consequently $P_2$ has a simple zero and
$P_1(p_t)=P_2'(p_t)$. Both exponents are zero. The monodromy is
nontrivial unipotent, since otherwise both solutions would be holomorphic
by Frobenius theory, whereas Abel's identity gives Wronskian
$\mathrm{const}\cdot U^2/P_2$ with a simple pole. Every other factor
is smooth there.

Let $\Gamma$ denote the joint linear closure. Its intersection with the
subgroup supported in this single factor is normal in the factor,
since the projection of $\Gamma$ is surjective. The powers of the local
unipotent give a positive-dimensional subgroup. Simplicity of
$\mathfrak{sl}_2$ and connectedness now give the full factor. This
isolates every nonzero parameter. If zero occurs, lift any element
of its factor to $\Gamma$ and cancel its other components using the product
already obtained. This last step avoids relying on $s=0$, which is also
singular when $t^2=1/9$ (Figure~\ref{fig:places}).
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=0.86cm,y=0.8cm,font=\small]
\draw[->,gray] (-1.55,0)--(10.15,0) node[right] {$\Re s$};
\draw[->,gray] (0,-2.1)--(0,2.35) node[above] {$\Im s$};
\draw[rust,very thick] (9,0)--(10,0);
\foreach \x in {0,1,9} {\draw[sea,very thick] (\x,0) circle (3.8pt);}
\foreach \x/\y in {0/0,9/0,0/1.732,0/-1.732}
 {\fill[rust] (\x,\y) circle(2.1pt);}
\node[below left] at (-.1,-.1) {$0$};
\node[below] at (1,-.12) {$1$};
\node[below] at (9,-.12) {$9$};
\node[right] at (.57,1.732) {$i\sqrt3$};
\node[right] at (.1,-1.732) {$-i\sqrt3$};
\draw[rust,->,thick] (.48,1.732) arc(0:303:.48);
\fill[ink] (2,0) circle(2pt) node[below] {$2$};
\draw[sea,very thick] (5,1.6) circle (3.8pt);
\node[right] at (5.22,1.6) {$t=0$};
\fill[rust] (5,.91) circle (2.1pt);
\node[right] at (5.22,.91) {$t=1/3$};
\end{tikzpicture}
\caption{Finite singular fibers for the parameters $t=0$ and $t=1/3$. Both families
degenerate at $0$ and $9$. A loop around $i\sqrt3$ acts on just the
second period space. The common base point $2$ is marked in black.}
\label{fig:places}
\end{figure}

\section{The positive chain forces translations}\label{sec:positive}

For fixed $t$ let $W_t$ be the two-dimensional space of absolute period
germs in $s$. Set
\[
 A_t(E)=\operatorname{area}\{(u,v):H_t\le E\},\qquad \rho_t(E)=A_t'(E).
\]
For $E>9$ the positive level is a compact regular oval. The coarea formula
identifies $\rho_t$ with its residue period, with orientation chosen for
positivity. Indeed $\dd x\wedge\dd y/f_{s,t}=\dd u\wedge\dd v/(H_t-s)$,
and in a graph chart the level measure is $|\dd u/\partial_v H_t|$.
Thus $\rho_t$ extends locally as a solution of \eqref{eq:pf}.
The Stieltjes representation
\begin{equation}\label{eq:stieltjes}
 S_t(s)=\int_9^\infty\frac{\rho_t(E)}{E-s}\dd E
\end{equation}
defines a single-valued function off $[9,\infty)$. On the open ray its
upper and lower values differ by $2\pi i\rho_t$ by local Cauchy integration.
In particular every continuation of $S_t$ differs from the original germ
by an element of $W_t$. To see this, perturb the path to cross the ray
transversally finitely many times and transport each added period along
the rest of the path.

\begin{lem}\label{lem:infinity}
For monodromy $M$ around infinity,
\[
 (M-1)^2W_t=0,\qquad (M-1)^2 S_t\ne0 .
\]
In particular the action on $S_t+W_t$ has no fixed point.
\end{lem}
\begin{proof}
The leading terms of the three coefficients of \eqref{eq:pf} are
$(1-t^2)^2$ times $s^5,3s^4,s^3$, respectively. The indicial polynomial
in $1/s$ is proportional to $(r-1)^2$. Hence infinity is regular singular
and each period has the form
\[
 s^{-1}\big(a(1/s)+b(1/s)\log s\big)
\]
with $a,b$ holomorphic at zero. An invariant period is $O(1/s)$.

The region $r\le R$ has area $3R^2$ by its six order triangles.
Squeezing the sublevel set by \eqref{eq:range} therefore gives
\[
 A_t(E)=3\log^2 E+O(\log E).
\]
If the oval period were invariant at infinity, integrating its
$O(1/E)$ bound would give $A_t(E)=O(\log E)$. In fact the Frobenius
expansion and integration show that
$\rho_t(E)=(6\log E+O(1))/E$.

Base a large circle just off the positive ray and cross the ray once.
The difference $(M-1)S_t$ is the oval period at the crossing, multiplied
by $\pm2\pi i$ and transported along the remaining arc. Transport along
this arc conjugates the full turn at the crossing to the based loop.
The difference is therefore noninvariant. Transferring the loop to the
original base point can add a period to the chosen branch of $S_t$,
which the second difference kills. This also rules out an invariant
element of $S_t+W_t$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:main}]
For a finite list as in Lemma~\ref{lem:product}, take the joint Zariski
closure $G$ of the affine actions on $S_{t_i}+W_{t_i}$. Its projection
onto the linear product is surjective, since images of algebraic group
morphisms are closed. Its kernel is a closed subgroup of the vector group
$\bigoplus_i W_{t_i}$, hence a linear subspace in characteristic zero.
Conjugation makes it a submodule for the linear product.

If projection of this kernel to one translation space vanished, the
affine action there would factor through the reductive linear product.
Such an action has a fixed point. Indeed, in the augmented linear
representation, complete reducibility gives an invariant lift of the
constant coordinate $1$. This contradicts Lemma~\ref{lem:infinity}.
Every projection is consequently nonzero. The standard representations
of the different factors are simple and pairwise inequivalent, so the
kernel is the entire direct sum.

Clear the denominators in a proposed polynomial relation among the pairs
$(S_{t_i},S_{t_i}')$ over the field of the corresponding periods and
their derivatives. Evaluate near $s=2$ where some coefficient survives
and all Wronskians are nonzero. Continuing before evaluation gives a
polynomial in the affine monodromy entries vanishing on $G$. Restrict
to the translation kernel. The coefficients remain fixed, while the
shift vector in each value-derivative plane ranges over $\C^2$ by the
Wronskian. This contradicts the surviving coefficient.

A relation over $\PP$ mentions only finitely many further period
parameters. Include these in the list, identifying opposite signs by
coordinate interchange. The finite result applies unchanged. Finally
include $t=0$ and use \eqref{eq:span} and $J_0=S$. This gives
\eqref{eq:jumpdegree}.
\end{proof}

\section{A positive remainder at fixed momentum}\label{sec:square}

At $s=1$ the symmetric denominator factors as
$(x+y)(1+x)(1+y)$. The square obtained from the two positive axes
makes it possible to eliminate all momentum derivatives at once.

\begin{prop}\label{prop:scalar}
With $j_k=J_k(1)$ one has $j_0=\pi^2/4$ and, for $k\ge1$,
\begin{equation}\label{eq:scalar}
 k^2j_k+3(3k-1)(3k-2)j_{k-1}=\frac{21k-6}{2k-1}.
\end{equation}
\end{prop}
\begin{proof}
Use $a=(x-1)/(x+1)$, $b=(y-1)/(y+1)$, $d=1-ab$,
$g=ab(a-b)$. The change of variables gives
\begin{equation}\label{eq:square}
 F(t)=\frac12\int_{[-1,1]^2}\frac{\dd a\dd b}{d-tg},\qquad
 j_k=\frac12\int_{[-1,1]^2}\left(\frac gd\right)^{2k}\frac{\dd a\dd b}{d}.
\end{equation}
Here $|g|\le d$ follows from $d^2-(a-b)^2=(1-a^2)(1-b^2)$.
Averaging $1/d$ under $b\mapsto-b$ and expanding gives
$j_0=2\sum_{n\ge0}(2n+1)^{-2}=\pi^2/4$.

For $m=2k-2$ define $P=aP_*/(2(m+1))$ and $Q(a,b)=P(b,a)$, where
\begin{align*}
 P_*={}&2(m+1)(9m+12)+3(m+1)(m+2)a^2-2(m+1)(m+2)a^3b\\
 &-(6m^2+21m+18)b^2-(33m^2+72m+36)ab\\
 &+(7m^2+24m+20)ab^3+(13m^2+24m+8)a^2b^2.
\end{align*}
The polynomial certificate is
\begin{equation}\label{eq:cert}
 \operatorname{div}\left(\frac{g^m}{d^{m+2}}(P,Q)\right)
 =\frac{g^m}{d^{m+3}}
 \left[(m+2)^2g^2+3(3m+4)(3m+2)d^2\right].
\end{equation}
For a direct check write $V=(P,Q)$ and expand
$dg\operatorname{div}V+mdV\cdot\nabla g-(m+2)gV\cdot\nabla d$.
It equals $g$ times the bracket on the right. The identity extends
across $g=0$, including for $m=0$.

At $(1,1)$ and $(-1,-1)$ both components of $V$ vanish to at least
second order. Inside the square $d$ is comparable to distance to the
respective corner. Thus the vector field in \eqref{eq:cert} is bounded
there, and its divergence is dominated by a multiple of the integrable
function $1/d$. Excising small arcs produces zero limiting flux.
The outward flux density on $a=1$ is
\[
 b^m\frac{(7m+10)((m+2)b+3(m+1))}{2(m+1)}.
\]
The odd term integrates to zero. Simultaneous negation and interchange
give equal integrals on all four edges. The total flux is
$12(7m+10)/(m+1)$. Integrating the right side of \eqref{eq:cert}
gives eight times the left side of \eqref{eq:scalar}, proving the claim.
\end{proof}

\begin{cor}\label{cor:tail}
Put $M_k=(3k)!/(k!)^3$. Then
\begin{equation}\label{eq:tail}
 \frac{\pi^2}{4}
 -3\sum_{k=1}^N\frac{(-1)^{k-1}(7k-2)}{(2k-1)k^2M_k}
 =\frac{(-1)^Nj_N}{M_N}.
\end{equation}
In particular $j_k=r_k+(-1)^kM_k\pi^2/4$ with $r_k\in\Q$.
The series in $t^{2k}$ of the two summands separately have radius
$1/\sqrt{27}$, while the series of $j_k$ has radius one.
\end{cor}
\begin{proof}
Divide \eqref{eq:scalar} by $(-1)^kk^2M_k$ and telescope using
$M_k/M_{k-1}=3(3k-1)(3k-2)/k^2$. Stirling's formula gives
$M_k\sim\sqrt3\,27^k/(2\pi k)$. Proposition~\ref{prop:limit} gives
$j_k\sim3/(8k^2)$, so $|r_k|\sim M_k\pi^2/4$.
\end{proof}

The infinite sum is known. Hou and Sun \cite[Remark 1.4]{HS} attribute
it to Chu and Zhang \cite[Example 24]{CZ}. Equation \eqref{eq:tail}
identifies its finite error with a signed multiple of a positive integral.
Figure~\ref{fig:cancel} illustrates the cancellation. An error in the initial datum is
amplified by $M_N$ under forward iteration, whereas starting backwards
with $0\le j_N\le 3/(8N^2)$ gives an interval for $j_0$ of width
$3/(8N^2M_N)$. For $N=100$ the width is less than $10^{-145}$.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=0.42cm,y=0.123cm,font=\small]
\draw[gray!50] (0,-4) grid[xstep=2.1cm,ystep=1.23cm] (20,30);
\draw[gray] (0,-4)--(0,30) (0,0)--(20,0);
\foreach \y in {0,10,20,30} \node[left] at (0,\y){$\y$};
\foreach \x in {0,5,10,15,20} \node[below] at (\x,-4){$\x$};
\node[below] at (10,-7.2){$k$};
\node[rotate=90] at (-2.5,13){$\log_{10}$ magnitude};
\draw[rust,thick] plot[mark=*,mark size=1.3pt] coordinates {(0,0.392239754) (1,1.170391004) (2,2.346482263) (3,3.617549036) (4,4.931942993) (5,6.271195627) (6,7.626583285) (7,8.993292056) (8,10.368383854) (9,11.749933446) (10,13.136610730) (11,14.527458287) (12,15.921764011) (13,17.318983882) (14,18.718692913) (15,20.120552782) (16,21.524289761) (17,22.929679257) (18,24.336534715) (19,25.744699484) (20,27.154040753)};
\draw[sea,thick] plot[mark=*,mark size=1.3pt] coordinates {(0,0.392239754) (1,-0.708645808) (2,-1.179804950) (3,-1.483885122) (4,-1.708786422) (5,-1.887317753) (6,-2.035360996) (7,-2.161821716) (8,-2.272197228) (9,-2.370120309) (10,-2.458117253) (11,-2.538016029) (12,-2.611182044) (13,-2.678662123) (14,-2.741276492) (15,-2.799679797) (16,-2.854402867) (17,-2.905882095) (18,-2.954480587) (19,-3.000503705) (20,-3.044210696)};
\node[anchor=west,rust] at (20.3,27){$M_k\pi^2/4$};
\node[anchor=west,sea] at (20.3,-2.7){$j_k$};
\end{tikzpicture}
\caption{Cancellation at $s=1$. The upper curve gives the magnitude
of the term involving $\pi^2$. The lower gives the positive remainder
after adding the rational term. At $k=20$ they differ by about thirty
orders of magnitude. Points use the exact recurrence \eqref{eq:scalar}.}
\label{fig:cancel}
\end{figure}

\section{A second extension on the deformation line}

\subsection{The equation and the moving domain}

Return to \eqref{eq:L}. On compact subdisks of $|t|<1$ we may sum
\eqref{eq:scalar} after multiplication by $t^{2k}$. Since
\[
 \frac{21k-6}{2k-1}=\frac{21}{2}+\frac{9}{2(2k-1)},
\]
this gives the first equation of \eqref{eq:inhom}. Equivalently,
averaging opposite signs in \eqref{eq:square} gives a holomorphic
function of $t^2$ off $[1,\infty)$ by integration of
$1/(2d(1-t^2(g/d)^2))$. This branch is regular at $t^2=-1/27$.
By contrast the homogeneous solution normalized at zero is
\[
 {}_2F_1\left(\tfrac13,\tfrac23;1;-27t^2\right)
 =\sum_{k\ge0}(-1)^kM_k t^{2k}.
\]
Its logarithmic divergence at hypergeometric argument one also follows
from the asymptotic for $M_k$.

For $0<t<1$, put $X=ta$, $Y=-tb$. Then \eqref{eq:square} becomes
\begin{equation}\label{eq:moving}
 F(t)=\frac12\int_{[-t,t]^2}
 \frac{\dd X\dd Y}{t^2+XY(1+X+Y)}.
\end{equation}
The corner singularities are integrable as in Proposition~\ref{prop:scalar}.
The denominator is the local $\mathbb P^2$ mirror polynomial.
Indeed, in the form $xy(x+y-\kappa)+1$ of \cite[\S6.2]{KZ}, take
$x=-\kappa X$, $y=-\kappa Y$ and divide by $-\kappa^3$ with
$t^2=-\kappa^{-3}$. The integration boundary in \eqref{eq:moving}
moves with the modulus. For comparison the constant term of
$(1+X+Y+t^2/(XY))^{-1}$, expanded on a small product torus for
sufficiently small $|t|$, gives the homogeneous series above. At
order $t^{2k}$ a constant term requires $k$ copies of each of the
three nonconstant monomials.

\subsection{Normalization of the discontinuity}

The loop $T$ changes $\ell$ by $-\pi i$. Thus $LB=t$. Since $1$ is
ordinary for $L$, this solution and all homogeneous solutions extend
holomorphically there. To find its initial data put $h=t-1$. Modulo
holomorphic terms the right side of the equation for $F$ is
\[
 -\frac{21}{4h}-\frac94t\log h .
\]
Changing from $\log(1-t)$ to $\log h$ adds a branch constant.
Take the local holomorphic solution of
\[
 LQ=-9t/4,\qquad Q(1)=0,\qquad Q'(1)=-3/4.
\]
The coefficient of $\partial_t^2$ in $L$ is $t^2(1+27t^2)/4$,
equal to seven at one. Thus $L(Q\log h)$ has the indicated logarithm
and a simple pole of residue $7Q'(1)=-21/4$. The difference
$F-Q\log h$ solves an ordinary equation with holomorphic forcing and
extends through one. It follows that $B=-4Q/9$ along the real stem.
This gives $B(1)=0$ and $B'(1)=1/3$. Changing the stem can add an
element of $W$ to the germ at the base point.

There is a direct comparison with the domain-wall tension
$\mathcal T$ of Krefl and Walcher \cite[(4.21)]{KW}. Write the nonzero
square-root forcing in their equation as $c\sqrt z$ to allow for
normalization. With $z=-t^2$, $\sqrt z=it$ and $z\partial_z=\theta$,
\[
 \big[\theta^3-3z\theta(3\theta+1)(3\theta+2)\big]\mathcal T
 =L\theta\mathcal T=ci t.
\]
In particular $B-(ci)^{-1}\theta\mathcal T\in W$ for common local
branches. Section~\ref{sec:cycles} fixes the period for the printed series.
The forcing for $F$ involves an additional logarithm at a point
ordinary for the equation of $B$.

\subsection{Independence of the two pairs}

\begin{lem}\label{lem:gauss}
The linear monodromy on $W$ has Zariski closure $\SL_2(\C)$.
There is no monodromy-invariant solution to $LB=t$.
\end{lem}
\begin{proof}
In the variable $w=-27t^2$ the equation is the Gauss equation with
parameters $(1/3,2/3;1)$. The exponents at zero and one are both
$(0,0)$, and those at infinity are $(1/3,2/3)$. The two finite local
monodromies are unipotent. If either were the identity or they shared
a fixed line, their product would have eigenvalue one, impossible at
infinity. In a basis of the two different fixed lines, powers give
Zariski dense subsets of the two opposite unipotent subgroups.
These generate $\SL_2$. The quadratic cover on punctured bases passes
to a finite-index subgroup, preserving the connected closure.
Further punctures at $\pm1$ do not shrink the linear image.

Write $D=t\partial_t$. A solution of $LB=t$ satisfies
\begin{equation}\label{eq:DB}
 D^2 B=\frac{4t-54t^2DB-24t^2B}{1+27t^2}.
\end{equation}
The system for $(B,DB,1)$ in ordinary derivative form has simple poles
at zero and the roots of $1+27t^2$, and is $O(1/t)$ at infinity.
An invariant solution thus has at most poles by regular singular growth
and is rational. A negative leading Laurent exponent at any of the
three finite singularities is impossible by the double indicial root
zero and analytic forcing. At all other finite points the equation is
ordinary. A nonzero polynomial of degree $n$ with leading coefficient
$a_n$ produces a term
$3(3n/2+1)(3n/2+2)a_n t^{n+2}$ in $LB$, also impossible.
\end{proof}

\begin{proof}[Functional assertion of Theorem~\ref{thm:transverse}]
For each loop $g$ put $d_g=\tfrac92(g\ell-\ell)$ and $d=d_T=-9\pi i/2$.
The equations give
\begin{equation}\label{eq:action}
 gB=B+w_g,\qquad gF=F+d_g B+v_g,\qquad w_g,v_g\in W,\quad v_T=0 .
\end{equation}
Consider first the action on $B+W$. The translation kernel of its
Zariski closure is an $\SL_2$-invariant subspace of $W$.
If zero, the reductive quotient would give a fixed point as in the
proof of Theorem~\ref{thm:main}, contrary to Lemma~\ref{lem:gauss}.
The kernel is therefore all of $W$.

Include $\ell$ in this action. Since $T$ fixes $W$ and $B$, its powers
supply all pure shifts of $\ell$ in the closure of this projected action.
By closedness of algebraic group images, lift any translation of $B$
and cancel its shift of $\ell$. We have obtained all translations
of $B$ by $W$ fixing $W$ and $\ell$. The cleared-relation argument
of Section~\ref{sec:positive}, using the Wronskian in $t$, gives independence of $B,B'$
over $K$. No control over $F$ in this projection is needed.

For the second pair, compose operators right to left. Then $gT$ and
$Tg$ agree on $W,B,\ell$, whereas
\[
 gT(F)=F+(d_g+d)B+v_g+d w_g,\qquad
 Tg(F)=F+(d_g+d)B+v_g.
\]
Consequently $gTg^{-1}T^{-1}$ fixes $K(B,B')$ pointwise and adds
$d w_g$ to $F$. The identity $w_{gh}=w_g+g w_h$ makes the span of
the $w_g$ invariant. It is nonzero by Lemma~\ref{lem:gauss}, hence all
of $W$. Integer combinations of two independent shifts are Zariski
dense in the plane, by successive univariate polynomial vanishing.
The Wronskian again carries the translations onto a dense set of
value-derivative pairs at a generic evaluation point. This yields
independence of $F,F'$ over $K(B,B')$, and the tower law gives four.
\end{proof}

\subsection{Minimal differential order}

\begin{proof}[Order assertions of Theorem~\ref{thm:transverse}]
Direct differentiation eliminates the logarithm:
\begin{equation}\label{eq:kill}
 (D-1)LF=R(t)=\frac{3t^2(5+2t^2)}{(1-t^2)^2},
 \qquad
 \left(D-\frac{tR'}R\right)(D-1)LF=0 .
\end{equation}
The last operator adds $t=\pm1$, where the logarithm branches,
and $t=\pm i\sqrt{5/2}$. The latter are apparent,
since $W,B,F$ all extend there on each local branch.

For the lower bounds let $V_\Delta$ be the complex span of the differences
$gF-F$. This space is invariant by the cocycle identity and contains
$B$ by the jump. It therefore contains every $w_g$ and hence $W$.
Conversely \eqref{eq:action} gives $V_\Delta=\C B+W$.
The dimension is three because $LB=t$. The span of all continuations
has dimension four, since $LF/t$ is nonconstant by \eqref{eq:kill}.

A rational-coefficient linear equation with rational forcing kills all
differences under its homogeneous operator. A homogeneous annihilator
kills every continuation. Additional poles of a proposed operator can be
avoided by perturbing the continuation paths. At an ordinary point an
order-$r$ homogeneous equation has solution dimension $r$, giving both
lower bounds. This proof of minimality uses only the linear monodromy
and nonsplitting from Lemma~\ref{lem:gauss}.
\end{proof}

\begin{cor}[Algebraic differential order]\label{cor:nonlinear}
Put $K_0=\C(t)(W,W')$. The functions $F,F',F''$ are algebraically
independent over $K_0$. The least order of a nonzero polynomial
differential equation for $F$ over $\C(t)$ is three.
\end{cor}
\begin{proof}
The loop $T$ fixes $K_0$ pointwise and sends $\ell$ to $\ell-\pi i$.
An algebraic relation for $\ell$ over $K_0$ would therefore give a
nonzero polynomial with infinitely many roots. By Theorem~\ref{thm:transverse},
$F,F'$ are algebraically independent over $K_0(\ell)$. Now
\[
 K_0(F,F',F'')=K_0(F,F',\ell),
\]
since the coefficients of $F''$ and $\ell$ in \eqref{eq:inhom} are
$t^2(1+27t^2)/4$ and $9t/2$ on the respective sides, both nonzero.
The common field has transcendence degree three over $K_0$.
The first equation of \eqref{eq:kill} attains order three over $\C(t)$.
\end{proof}

The coefficient field matters here. Adjoining $\ell$ makes the
second-order equation \eqref{eq:inhom} available. These conclusions
concern functions and leave the arithmetic of $S_{1/2}(1)$ open.

\section{The real cut and its period correction}\label{sec:cycles}

The equation $LB=t$ determines $B$ only up to a homogeneous solution.
We now compute the correction selected by the positive integration
domain. We use $x$ for the argument of $F$ and $t$ for a point on
the positive cut, then continue $B$ through $1$ along the real axis.

\subsection{The jump as a density}

\begin{prop}\label{prop:cut}
For $t>1$ and $|x|<1$ one has
\begin{align}
 B(t)&=\frac23\int_1^t\frac{\dd u}{u\sqrt{(u-1)^2+4t^2/u}},
 \label{eq:cut}\\
 F(x)&=\frac92\int_1^\infty\frac{B(t)}{1-x^2/t^2}\frac{\dd t}{t},
 & J_k(1)&=\frac92\int_1^\infty B(t)t^{-2k-1}\dd t .\label{eq:recover}
\end{align}
In particular the discontinuity determines all the remainders in
\eqref{eq:tail}.
\end{prop}

\begin{proof}
Use the chambers of Proposition~\ref{prop:limit} at $s=1$, where
$H-1=D_1/(ab)$. Put $p=(1-a)/(1+a)$ and $q=(1-b)/(1+b)$. Summing
the even moments gives
\[
 F(x)=3\int_{[0,1]^2}\frac{\dd p\dd q}{(1+pq)(1-x^2R^2)},
 \qquad R=\frac{N}{D_1}=\frac{pq(p+q)}{1+pq}.
\]
For fixed $p>0$ the function $R$ increases from $0$ to $p$ with
$R_q=p(p+2q+pq^2)/(1+pq)^2$. The pushforward of
$\dd p\dd q/(1+pq)$ under $R$ has density
\[
 \rho(r)=\int_r^1\left.\frac{1}{(1+pq)R_q}\right|_{R=r}\dd p,
 \qquad 0<r<1 .
\]
This density is locally analytic by implicit inversion on compact
intervals. The measure is finite and neither endpoint carries an atom.
The resulting integral continues $F$ off the rays $(-\infty,-1]$ and
$[1,\infty)$. In the partial fractions of $(1-x^2r^2)^{-1}$ only
$1/[2(1-xr)]$ is singular at $x=t>1$. The Cauchy boundary formula
at $r=1/t$ gives
\[
 F(t+i0)-F(t-i0)=3\pi i\,\rho(1/t)/t.
\]
The counterclockwise loop based to the left passes below $1$ first.
On the upper lip the continuation of $TF-F$ is therefore the lower
value minus the upper one. Hence $B(t)=2\rho(1/t)/(3t)$, initially
near $1$ and then along the cut.

Set $u=tp$, $v=tq$ and $P(X,Y)=t^2+XY(1+X+Y)$ as in
\eqref{eq:moving}. Then $P(-u,-v)=t^2(1+pq)(1-tR)$. At the positive
root $v=(1-u+\sqrt{(u-1)^2+4t^2/u})/2$ we obtain
\[
 -\partial_v[P(-u,-v)]=t^2(1+pq)R_q=u\sqrt{(u-1)^2+4t^2/u}.
\]
Changing $p$ to $u$ proves \eqref{eq:cut}. Dropping $(u-1)^2$
bounds $B(t)$ by $2(\sqrt t-1)/(3t)$ and hence $\rho(r)$ by
$r^{-1/2}$. Now substitute $r=1/t$ in the density integral for $F$
and expand uniformly on compact subdisks to get \eqref{eq:recover}.
\end{proof}

\subsection{One traversal of the real curve}

For $t>0$ let $E_t$ be the smooth completion of
$X+Y+Z=-1$, $XYZ=t^2$. The intersections at infinity are simple,
and an affine singularity would require $X=Y=Z=-1/3$.
Orient the real curve by its holomorphic differential
$\omega=-\dd X/P_Y$ and write $\Omega(t)=\oint_{E_t(\R)}\omega$
for one positive traversal. Denote the odd solution of $L\mathcal H=t$
regular at zero by
\[
 \mathcal H(t)=4t\,{}_3F_2\left(1,\tfrac56,\tfrac76;
             \tfrac32,\tfrac32;-27t^2\right).
\]
Its series follows by substitution in \eqref{eq:L}. Continue along
the positive axis.

\begin{prop}\label{prop:period}
For all $t>0$ the real-stem normalization gives
\begin{equation}\label{eq:ninth}
 B(t)=\mathcal H(t)-\frac{\Omega(t)}9 .
\end{equation}
Let $\gamma_+$ and $\gamma_-$ run from $C_*=(-t,t,-1)$ to
$D_*=(t,-t,-1)$ along the real curve, respectively with and against
its orientation, without extra winding. Then
\begin{equation}\label{eq:arcs}
 \int_{\gamma_\pm}\omega=\frac32\mathcal H(t)\ \pm\ \frac12\Omega(t).
\end{equation}
\end{prop}

\begin{proof}
The root in the proof of Proposition~\ref{prop:cut} parametrizes the
sector $X,Y<0<Z$ by $(-u,-v,u+v-1)$, $0<u<\infty$. Write
\[
 Q=u^2(u-1)^2+4t^2u,\quad f=Q^{-1/2},\quad
 I=\int_0^\infty f\dd u,\quad J=\int_1^t f\dd u .
\]
Here $\omega=f\dd u$. The other two sectors are its successive images
under $\sigma(X,Y,Z)=(Z,X,Y)$. In projective coordinates the first
runs from $[0:-1:1]$ to $[-1:0:1]$, the image of its start under
$\sigma$. The sectors join into one loop and exhaust the real curve,
since exactly two affine coordinates are negative. The real automorphism
$\sigma$ acts on the differential by a real cube root of unity, hence
trivially. Thus $\Omega=3I$.

The following differentiation identity checks both the closed period
and the moving endpoint independently of the jump computation.
\[
 Lf=\partial_u G,\qquad
 G(u,t)=-\frac{t^2u^2(6t^2+6u^3-15u^2+11u-2)}{Q^{3/2}} .
\]
On compact positive $t$-intervals, $f$ and its first two $t$-derivatives
are $O(u^{-1/2})$ at zero and $O(u^{-2})$ at infinity. The boundary
values of $G$ vanish, so $LI=0$. At the moving endpoint we get
\[
 LJ=G(t,t)-G(1,t)+
 \left[\frac{t(1+27t^2)}4(2tf_t+tf_u+f)+\frac{27t^3}2 f\right]_{u=t}
 =\frac{3t}{2}.
\]
Since $J(1)=0$ and $J'(1)=1/2$, uniqueness gives $B=2J/3$ on
the full positive axis.

Put $a=\int_0^1 f\dd u$ and $b=\int_1^\infty f\dd u$. Swapping
$X,Y$ exchanges the sector ends, reverses the differential and takes
$u=1$ to $u=t$. Thus $\int_0^t f\dd u=b$, so $I+2J=3b-a$.
To fix both homogeneous constants we need the constant terms as
$t\downarrow0$.

In $b$, substituting $x=1-1/u$ gives
\[
 b=\int_0^1\frac{\dd x}{\sqrt{x^2+4t^2(1-x)^3}}
   =\operatorname{arsinh}(1/(2t))+o(1)=-\log t+o(1).
\]
Indeed, replacing $(1-x)^3$ by $1$ changes the integrand by at most
a constant times $t^2x/(x^2+t^2)^{3/2}$ on the first half and by
$O(t^2)$ on the second. For $a$, subtract $(u^2+4t^2u)^{-1/2}$ on
the first half and $((1-u)^2+4t^2)^{-1/2}$ on the second.
The nonnegative differences tend to $1/(1-u)$ and $1/u$ respectively
and are bounded by those functions, by factoring $1-u$ or $u$ from
a lower bound for $\sqrt Q$. Dominated convergence gives
\[
 a=2\operatorname{arsinh}(1/(2\sqrt2\,t))
    +\operatorname{arsinh}(1/(4t))+2\log 2+o(1)=-3\log t+o(1).
\]
It follows that $(I+2J)/3$ solves $Ly=t$ and tends to zero.
The homogeneous equation has a regular solution with value one and
a logarithmic second solution by reduction of order, since its
Wronskian is proportional to $1/[t(1+27t^2)]$. Hence $(I+2J)/3$
equals $\mathcal H$, proving \eqref{eq:ninth}.

Measure position from the start of the first sector by integrating
$\omega$. The endpoints $A_*=(-1,-t,t)$ and $P_*=(-t,-1,t)$
of the cut path have positions $a,b$. Thus $D_*=\sigma P_*$
has position $I+b$ and $C_*=\sigma^2 A_*$ has position $2I+a$.
The two signed arc lengths are $2I+J$ and $J-I$.
Their sum is $3\mathcal H$ and their difference is $\Omega$,
which proves \eqref{eq:arcs}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=3.85cm,y=1cm,>=stealth,font=\small]
\foreach \i in {0,1,2,3}{
 \draw[ink!45] (\i,-.64)--(\i,.18);
 \fill[ink] (\i,0) circle(1.6pt);
}
\draw[ink,->] (0,0)--(3.06,0);
\foreach \x/\lab in {0/0,1/I,2/2I,3/3I}{
 \node[below,ink] at (\x,-.64) {$\lab$};
}
\foreach \x/\lab in {.4/A_*,.6/P_*,1.6/D_*,2.4/C_*}{
 \fill[ink] (\x,0) circle(1.9pt);
 \node[below] at (\x,-.04) {$\lab$};
}
\draw[ink,thick,->] (.4,.29)--node[above]{$J$}(.6,.29);
\draw[rust,very thick,->] (2.4,.29)--node[above]{$\gamma_-$}(1.6,.29);
\draw[sea,very thick,->] (2.4,1.02)--node[above]{$\gamma_+$}(3,1.02);
\draw[sea,very thick,->] (0,1.02)--node[above]{$\gamma_+$}(1.6,1.02);
\foreach \x in {1.6,2.4}{\draw[dotted] (\x,.05)--(\x,1.02);}
\end{tikzpicture}
\caption{The real curve cut open at infinity for $t>1$, with $0$
and $3I$ identified. Each sector has period length $I$. The positive
arc crosses the seam and the negative arc runs directly back to $D_*$.
The marked positions are schematic.}\label{fig:arcs}
\end{figure}

At $t=1$ the cut path collapses. Equation~\eqref{eq:ninth} then gives
$\mathcal H(1)=\Omega(1)/9$. For general $t$, the sum of the two
oriented arcs in Figure~\ref{fig:arcs} has boundary $2(D_*-C_*)$.
Each individual arc retains a half-period term.

\subsection{Comparison with the domain-wall tension}

Take $z=-t^2$ and $\sqrt z=it$, so $z\partial_z=\theta$. Write
$\mathcal T_{22}$ for the series printed in \cite[(4.22)]{KW},
\[
 \mathcal T_{22}=2i\,\Gamma(3/2)^2
 \sum_{n\ge0}\frac{\Gamma(3n+3/2)}{\Gamma(n+3/2)^3}z^{n+1/2}.
\]
Its leading term is $2i\sqrt z$. Applying $L\theta$ gives
$(i/4)\sqrt z$, since the gamma ratio cancels all higher terms.
Equation (4.21) there has right side $-\sqrt z/4$. Thus with the
same square root the pure half-power solution of (4.21) is
$\mathcal T_{21}=i\mathcal T_{22}$. Comparing the leading terms and
using uniqueness at zero gives
\[
 \mathcal H=-4\theta\mathcal T_{22}=4i\theta\mathcal T_{21},
 \qquad B=-4\theta\mathcal T_{22}-\Omega/9 .
\]
This comparison uses the two printed normalizations.

To relate the arcs to \cite[(5.11)--(5.15)]{Wal}, write $h=3\psi
=-t^{-2/3}$, so $z=h^{-3}$. The Hesse cubic and its map to $E_t$ are
\[
 x_1^3+x_2^3+x_3^3=h x_1x_2x_3,\qquad
 (X,Y,Z)=-\frac{(x_1^3,x_2^3,x_3^3)}{h x_1x_2x_3}.
\]
At $x_1+x_2=0$ the nonzero roots satisfy $(x_3/x_1)^2=-h$,
where (5.14) prints $h$ under the square root. We use the roots
on the cubic. They map to $C_*,D_*$, the two pole corners of
\eqref{eq:moving} for $0<t<1$. Indeed
$P(e,Y)=e(Y+1)(Y+e)$ for $e=\pm t$. In projective coordinates
$(X+Y+Z)^3=h^3XYZ$, so taking real cube roots gives a unique real
preimage even at infinity. Both arcs therefore lift uniquely.

Put $r=x_1/x_2$ and $y=x_3/x_2$. The endpoints have $r=-1$.
Differentiating $r^3+1+y^3=hry$ gives
\[
 \left.\theta\log y\right|_r=-\frac{hr}{3(3y^2-hr)},\qquad
 \omega=-\frac{3hr}{3y^2-hr}\,\mathrm d\log r
\]
for the pulled-back differential. Detour the lifts in small discs
around zeros and poles of $r,y$ and critical points of $r$. This
preserves the compact relative homology classes and the integrals of
$\omega$. Choose continuous logarithms on each path. Locally in $t$
one may keep the projected $r$-paths fixed by inverse continuation
on compact paths, since $3y^2-hr=-2h\ne0$ also at the endpoints.
Thus there are no endpoint terms in
\[
 U=\int_{\widetilde\gamma_++\widetilde\gamma_-}\log y\,\mathrm d\log r,
 \qquad \theta U=\frac19\int_{\gamma_++\gamma_-}\omega
                =\frac{\mathcal H}{3}.
\]
Hence $U=-4\mathcal T_{22}/3+\mathrm{constant}$ on compatible
local branches. The form in \cite[(5.15)]{Wal} is proportional to
$-\log y\,\mathrm d\log r$ in this chart. Our calculation specifies
the derivative for the doubled chain above. It leaves the additive
constant and the choice of contour in that reference open.

\appendix
\section{Reproducing the quartic reduction}\label{app:code}

The following Python code uses exact polynomial arithmetic in SymPy.
The pivot test verifies consistency of the nine equations for the seven
coefficients of $R$ in Lemma~\ref{lem:quartic}. The last test checks the
solution after multiplication by the common elimination denominator.
\begingroup\small
\begin{verbatim}
import sympy as m
from sympy.polys.matrices import DomainMatrix
s,t,y = m.symbols('s t y')
a,b = 1-t,1+t
q = (b*y**2+(3-s)*y+a)**2 - 4*y*(a*y+b)**2
U = a*b*s+12*t**2
V = U-1-3*t**2
Z = (s*s+27*t*t)*(s-9)
assert m.expand(m.discriminant(q,y)-256*Z*V**3) == 0
P2 = Z*V*U
P1 = P2.diff(s)-2*a*b*Z*V
P0 = (s-3)*(U**2-3*t*t*(t*t+3)**2)
H = P2*(3*q.diff(s)**2-2*q*q.diff(s,2))
H += -2*P1*q*q.diff(s)+4*P0*q*q
def col(f):
    p = m.Poly(f,y)
    assert p.degree() <= 8
    return m.Matrix([p.nth(i) for i in range(9)])
A = m.Matrix.hstack(*[col(4*q*m.diff(y**j,y)-6*q.diff(y)*y**j)
                       for j in range(7)])
M = DomainMatrix.from_Matrix(A.row_join(col(H))).to_dense()
E,den,piv = M.rref_den()
assert piv == tuple(range(7))
assert den != M.domain.zero
v = E.to_Matrix()[:7,7]
assert all(m.expand(e)==0 for e in A*v-M.domain.to_sympy(den)*col(H))
\end{verbatim}
\endgroup

\section{A rational enclosure at half deformation}\label{app:bound}

The scalar recurrence supplies a check at a parameter where the
two separate series in Corollary~\ref{cor:tail} both diverge. Write
$P_m(X)=\sum_{k=0}^m j_k(X)4^{-k}$, where $j_0(X)=X$ and the
subsequent terms are given by \eqref{eq:scalar}. Each $P_m$ is affine
over $\Q$. Proposition~\ref{prop:limit} gives
\[
 0<F(1/2)-P_m(\pi^2/4)
 \le \frac{3}{8(m+1)^2}\sum_{k=m+1}^{\infty}4^{-k}
 =\frac{1}{2(m+1)^2\,4^{m+1}} .
\]
For an entirely rational evaluation put
\[
 A_n(d)=\sum_{j=0}^{n-1}\frac{(-1)^j}{(2j+1)d^{2j+1}},\qquad
 \begin{aligned}
 p_-&=16A_{40}(5)-4A_{41}(239),\\
 p_+&=16A_{41}(5)-4A_{40}(239).
 \end{aligned}
\]
The alternating series bounds and Machin's identity give
$0<p_-<\pi<p_+$. Evaluate $P_{20}$ at $p_-^2/4$ and $p_+^2/4$.
Taking the smaller endpoint and adding the tail bound to the larger
one gives, with outward rounding,
\[
 2.5210352338419572<S_{1/2}(1)<2.5210352338419576 .
\]
The individual terms in the affine representation are much larger
than the final interval. No floating-point subtraction is needed for
these inequalities.

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and
AI systems. The proofs, text, software and other artifacts of this program
were primarily generated by AI coding harnesses (OpenAI Codex and Anthropic
Claude Code) operating adversarially: results were reviewed in multi-model
audits, each system checking work produced by the other. The author designed
and directed the research program.\par
The decision to circulate this note, and the judgment that the process
behind it makes the results worth a referee's time, are the author's; the
mathematics itself awaits external verification. The results are offered as
proof candidates pending external review, and no claim in this note should be
treated as established until that review has occurred. The computer checks
described in Appendices~\ref{app:code} and~\ref{app:bound} and in the
accompanying scripts verify finite identities and enclosures; the numerical
comparisons in those scripts are diagnostics and enter no proof.


\begin{thebibliography}{99}
\raggedright
\bibitem{Ber} D. Bertrand,
\emph{Unipotent radicals of differential Galois group and integrals
of solutions of inhomogeneous equations}.
\href{https://www.imj-prg.fr/preprints/239.pdf}{IMJ preprint 239}.
\bibitem{BKV} S. Bloch, M. Kerr and P. Vanhove,
\emph{Local mirror symmetry and the sunset Feynman integral}.
\arxiv{1601.08181}.
\bibitem{BV} S. Bloch and P. Vanhove,
\emph{The elliptic dilogarithm for the sunset graph}.
\arxiv{1309.5865}.
\bibitem{CZ} W. Chu and W. Zhang,
\emph{Accelerating Dougall's \({}_5F_4\)-sum and infinite series involving
$\pi$}. Math. Comp. \textbf{83} (2014), 475--512.
\href{https://doi.org/10.1090/S0025-5718-2013-02701-9}{doi:10.1090/S0025-5718-2013-02701-9}.
\bibitem{Esk} P. Eskandari,
\emph{Tannakian fundamental groups of blended extensions}.
\arxiv{2407.01379}.
\bibitem{HS} Q.-H. Hou and Z.-W. Sun,
\emph{Evaluations of some series via the WZ method}.
\arxiv{2604.15172}.
\bibitem{KZ} A. Kanazawa and J. Zhou,
\emph{Lectures on BCOV holomorphic anomaly equations}.
\arxiv{1409.4105}.
\bibitem{KNS} A. Klemm, C. Nega and R. Safari,
\emph{The $l$-loop banana amplitude from GKZ systems and relative
Calabi--Yau periods}. \arxiv{1912.06201}.
\bibitem{KW} D. Krefl and J. Walcher,
\emph{The real topological string on a local Calabi--Yau}.
\arxiv{0902.0616}.
\bibitem{LV} P. Lairez and P. Vanhove,
\emph{Algorithms for minimal Picard--Fuchs operators of Feynman integrals}.
\arxiv{2209.10962}.
\bibitem{LR} S. Laporta and E. Remiddi,
\emph{Analytic treatment of the two loop equal mass sunrise graph}.
\arxiv{hep-ph/0406160}.
\bibitem{Long} C. D. Long,
\emph{The arithmetic of the equal-mass sunrise Feynman integral}.
\href{https://hexagonmath.org/2612.01948v1}{Hexagon 2612.01948v1} (2026).
\bibitem{UU} D. Ulmer and G. Urz\'ua,
\emph{Bounding tangencies of sections on elliptic surfaces}.
\arxiv{2002.01906}.
\bibitem{Wal} J. Walcher,
\emph{Evidence for tadpole cancellation in the topological string}.
\arxiv{0712.2775v2}.
\end{thebibliography}
\end{document}